\documentclass[a4paper,11pt]{amsart}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,tikz}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Tighter upper and lower bounds on independent sets in penny graphs},pdfauthor={Tom de Groot}}
\definecolor{sea}{RGB}{0,101,109}
\definecolor{rust}{RGB}{141,64,26}
\tikzset{wire/.style={draw=black!68,line width=.48pt},
  extra/.style={draw=rust,line width=.65pt,densely dashed},
  joint/.style={draw=rust,fill=white,line width=.94pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\J}{\mathrm i\sqrt3}
\newcommand{\ang}[1]{#1^\circ}
\newcommand{\given}{\mid}
\title{Tighter upper and lower bounds on independent sets in penny graphs}
\author{Tom de Groot}
\date{}
\begin{document}
\begin{abstract}
Let $g(n)$ be the minimum independence number of a penny graph on $n$ vertices.
We prove that $\lim_{n\to\infty}g(n)/n$ lies between $(5-\sqrt5)/10$ and
$69/221=5/16-1/3536$.
For the lower bound we couple Markov chains on paths to obtain a random
independent set in which every vertex has probability $(5-\sqrt5)/10$ of inclusion.
For the upper bound we construct a periodic packing with $442$ sites per cell
whose square arrays of $M^2$ cells, after boundary deletions, have independence
number exactly $138M^2$.
\end{abstract}
\maketitle

\section{Introduction}

Given $n$ points in the plane at pairwise distances at least one, how
many can we always choose at pairwise distances strictly greater than one?
This is Erd\H{o}s's problem~\cite{Bloom}. Write $G(P)$ for the graph on a
finite set $P\subset\mathbb R^2$ at pairwise distances at least one, joining
two points when their distance is one. Equivalently, $G(P)$ is the contact
graph of the disks of diameter one centred at the points of $P$. Such graphs
are called \emph{penny graphs}. In terms of the independence number $\alpha$,
the quantity in question is $g(n)=\min_{|P|=n}\alpha(G(P))$.

Placing two sets far apart gives $g(n+m)\le g(n)+g(m)$. In particular, if
$n=qm+s$ with $0\le s<m$, then $g(n)\le qg(m)+s$. Taking the upper
limit after division by $n$, and then the infimum over $m\ge1$, shows that
$g(n)/n$ tends to $c=\inf_{m\ge1}g(m)/m$.
The four colour theorem gives $c\ge1/4$ by planarity. Swanepoel~\cite{Sw}
proved $c\ge8/31$, and Jeong~\cite{Jeong} obtained $c\ge5/19$.
In the other direction, a construction of Pach and T\'oth~\cite{PT}
gives $c\le5/16$.

\begin{theorem}\label{main}
Put $p=(5-\sqrt5)/10$. For every $n\ge1$ we have $g(n)\ge\lceil pn\rceil$,
and
\[
  \frac{5-\sqrt5}{10}\ \le\ \lim_{n\to\infty}\frac{g(n)}n\
    \le\ \frac{69}{221}=\frac5{16}-\frac1{3536}.
\]
\end{theorem}

A triangular lattice suggests selecting points row by row. The difficulty
for a general packing is that a row can end and another begin while both
still have contacts with the same third row. We add just enough edges to
make the contacts between rows fall into alternating paths. The conditional
law needed at the beginning of each such path can vary with the choices
already made. A coupling that allows this variation gives the lower bound
even for arbitrary nonnegative vertex weights.

For the upper bound we join small graphs along single vertices. The choice
of which graph counts a shared vertex can depend on the independent set.
This allows an extra edge in each local calculation. The resulting savings
are small but persist in two independent directions of translation.

\section{Rows and alternating paths}

Fix $P$ and take generic orthogonal axes. We exclude horizontal and vertical
contacts, contacts inclined at $\ang{30}$ to the horizontal, and equal
abscissae of distinct contact midpoints. There are only finitely many
directions to exclude, since two unit segments with the same midpoint
would have all their ends on a circle of diameter one, on which separated
points must be antipodal. Orient contacts inclined at less than $\ang{30}$
to the horizontal to the right, and all others upwards. Call the latter
\emph{cross contacts}. The angle between any two contacts at a point is
at least $\ang{60}$. Thus a point has at most two upper neighbours by
cross contacts, one on either side of the vertical, and similarly below.

Join the two upper neighbours whenever both exist, and do the same for two
lower neighbours, suppressing repeated edges. We call the rightward contacts
and these added edges, directed to the right, \emph{steps}. We shall avoid
selecting both ends of a step even when its length exceeds one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.22cm,y=1.22cm,font=\small,line cap=round]
  \coordinate (p0) at (0.0000,0.0000);
  \coordinate (p1) at (1.1800,0.0800);
  \coordinate (p2) at (2.3600,0.0400);
  \coordinate (p3) at (3.3381,-0.1679);
  \coordinate (q0) at (0.5355,0.8446);
  \coordinate (q1) at (1.7973,0.8667);
  \coordinate (q2) at (3.0291,0.7831);
  \coordinate (q3) at (4.0194,0.6440);
  \coordinate (r0) at (1.1528,1.6313);
  \coordinate (r1) at (2.4665,1.6098);
  \coordinate (r2) at (3.6448,1.5712);

  \foreach \v in {p0,p1,p2,p3,q0,q1,q2,q3,r0,r1,r2}{
    \draw[fill=sea!5,draw=black!22,line width=.35pt] (\v) circle (.5);
  }

  \draw[black!45,densely dotted,line width=.6pt]
    (-0.433,0.0000)--(p0) (p3)--(3.7711,-0.1679)
    (0.1025,0.8446)--(q0) (q3)--(4.4524,0.6440)
    (0.7198,1.6313)--(r0) (r2)--(4.0778,1.5712);
  \node[left] at (-0.45,0.00) {$D_1$};
  \node[left] at (0.08,0.84) {$D_2$};
  \node[left] at (0.70,1.63) {$D_3$};

  \draw[wire,line width=.65pt]
    (p0)--(q0)--(p1)--(q1)--(p2)--(q2)--(p3)
    (q0)--(r0)--(q1)--(r1)--(q2)--(r2)--(q3);

  \draw[sea,thick,dashed] (p0)--(p1)--(p2) (q0)--(q1)--(q2) (r0)--(r1)--(r2);
  \draw[sea,line width=1.15pt] (p2)--(p3) (q2)--(q3);

  \draw[rust,thin] (1.4887,-0.45)--(1.4887,1.28);
  \fill[rust] (1.4887,0.4733) circle (1.9pt);
  \node[below,rust] at (1.4887,-0.44) {$t$};
  \node[below=2pt] at (p1) {$u$};
  \node[above=3pt] at (q1) {$v$};

  \foreach \v in {p0,p1,p2,p3,q0,q1,q2,q3,r0,r1,r2}{
    \fill (\v) circle (1.75pt);
  }

  \begin{scope}[shift={(5.55,0.75)},scale=1.55]
    \coordinate (A) at (.8660254,-.5);
    \coordinate (B) at (.8660254,.5);
    \coordinate (C) at (1.7320508,0);
    \draw[black!35,densely dotted] (0,0)--(1.95*0.866,-1.95*0.5) (0,0)--(1.95*0.866,1.95*0.5);
    \draw[black!30,thin] (-32:1) arc (-32:32:1);
    \draw[black!42,densely dotted] (A)--(B)--(C)--cycle;
    \path[fill=sea!12,draw=sea,semithick] (A) arc (-90:-30:1)
      arc (30:90:1) arc (150:210:1)--cycle;
    \draw[sea,line width=1.1pt] (-30:1) arc (-30:30:1);
    \draw[->,rust,semithick] (0,0)--(1.26,.14);
    \foreach \z/\pos in {A/below,B/above,C/right}{
      \fill (\z) circle (1.35pt) node[\pos] {$\z$};
    }
    \fill (0,0) circle (1.35pt) node[left] {$0$};
    \node[font=\scriptsize,black!65] at (0.55,-0.52) {$-30^\circ$};
    \node[font=\scriptsize,black!65] at (0.55,0.52) {$+30^\circ$};
  \end{scope}
\end{tikzpicture}
\caption{Three rows of the completed graph. Dashed segments are added steps,
and the dotted ends are horizontal extensions. The vertical line passes
through the midpoint of $uv$. At right, the region containing the step vectors.}
\label{fig:rows}
\end{figure}

\begin{lemma}\label{rows}
The completed graph is plane. Its steps form disjoint directed paths,
called rows, including isolated vertices. With $h=\sqrt3/2$, each step
has horizontal displacement in $(h,2h)$ and absolute slope less than
$1/\sqrt3$.
\end{lemma}
\begin{proof}
Write a step vector as $s(\cos\theta,\sin\theta)$. For an added step it
is, up to reflection in the horizontal axis, the sum of two unit vectors
at angles $-\gamma,\varphi$, with $\ang{30}<\gamma,\varphi<\ang{90}$.
Thus $|\theta|=|\varphi-\gamma|/2<\ang{30}$ and
$s=2\cos((\gamma+\varphi)/2)$. In particular $1\le s<\sqrt3$, by
separation, and $s<2\cos(\ang{30}\pm\theta)$ for either sign since
$(\gamma+\varphi)/2>\ang{30}+|\theta|$. These inequalities also hold
for a rightward contact. They give the claimed horizontal displacement
and slope. The absolute vertical displacement is less than $1/2$, since
for an added step it is $|\sin\varphi-\sin\gamma|$.

Every step vector lies in the interior of the Reuleaux triangle formed
by the three closed unit disks centred at $A=(h,-1/2)$, $B=(h,1/2)$
and $C=(2h,0)$ (Figure~\ref{fig:rows}). Indeed, the two cosine
inequalities give the first two disk conditions. For the third, the
squared distance to $C$ minus one is
$s^2-2\sqrt3s\cos\theta+2<(s-1)(s-2)\le0$.
This intersection has diameter one. To see this, take a unit direction
in the sector spanned by $B-A,C-A$. The projection of any point of the
intersection relative to $A$ lies in $[0,1]$ in this direction. The upper
bound follows from the disk at $A$, and the lower from the nonnegative
scalar products with $B-A,C-A$ given by the other two disks. The three
such sectors and their negatives cover the circle. Two interior vectors
therefore differ by less than one. Separation gives at most one successor
and one predecessor at every point. Increasing abscissa rules out cycles.

For any edge $uv$ of the completed graph and any other site $w$, expansion
of the square gives, for $0\le t\le1$,
\[
 |w-((1-t)u+tv)|^2=(1-t)|w-u|^2+t|w-v|^2-t(1-t)|u-v|^2
 \ge1-|u-v|^2/4>1/4 .
\]
Thus a unit edge cannot cross any edge, as one of its ends would be within
$1/2$ of the crossing. Two steps of different rows cannot cross either.
On their common horizontal projection the difference of ordinates is
affine and varies by less than one, whereas at both ends its absolute
value exceeds $1/2$ by the same estimate.
\end{proof}

Extend each row $D$ horizontally by $h/2$ at each end, and let $J_D$
be its closed interval of abscissae. No extension reaches another row,
by the last estimate, and two extensions cannot meet since $h<1$.
Every site off $D$ is still at distance greater than $1/2$ from the
extended row, since on an extension the distance is at least $1-h/2$.
Order the rows so that on an overlap the lower row comes first.
Indeed, a shortest directed cycle of these comparisons would have no
chord. On a cycle of length at least four the two neighbours of an interval
with smallest right endpoint both contain that endpoint, giving a chord.
Three pairwise intersecting intervals have a common point, where vertical
order is transitive.

\begin{lemma}\label{mid}
For an upward contact $uv$ let $t=(x_u+x_v)/2$. The rows of $u$ and $v$
are distinct and occur in this order. No row $D$ strictly between them
has $t\in J_D$.
\end{lemma}
\begin{proof}
Both extended rows project onto $t$, since $|x_u-x_v|<h$. At $t$
their heights differ from $y_u,y_v$, respectively, by less than
$h/(2\sqrt3)=1/4$. As $y_v-y_u>1/2$, this proves the first assertion.
A point of an intervening row at $t$ would lie between these two row
heights. If its ordinate is in $[y_u,y_v]$, its distance to the nearer
endpoint is at most $|u-v|/2=1/2$. Otherwise it differs from one endpoint
by less than $1/4$ vertically and $h/2$ horizontally. Both alternatives
contradict the distance estimate for extended rows.
\end{proof}

Process rows in this order. A processed site is \emph{active} while it
has a contact to an unprocessed row. All its upward contacts go to the
same row by construction, so they expire together. List the active sites
by the leftmost midpoint abscissa of their pending contacts. This respects
the order on each row, since successive sites are more than $h$ apart
horizontally and midpoint displacements are less than $h/2$.

When row $D$ is processed, all pending contacts into $D$ have midpoints
over $J_D$. All other pending contacts have midpoints outside $J_D$ by
Lemma~\ref{mid}. Hence the old list is of the form $L,M,H$, where $M$
consists of the sites with contacts into $D$. The new list is $L,D',H$,
where $D'$ is the subsequence of $D$ with upward contacts. The interval
$J_D$ specifies the insertion position even when $M$ is empty.

\begin{lemma}\label{alternation}
The contacts from $M$ into $D$ split, in midpoint order, into alternating
paths. Each path uses a consecutive part of $M$ on a single row and a
consecutive part of $D$, in the respective row orders. The parts occur
in the same order on both lists.
\end{lemma}
\begin{proof}
The upper endpoints occur in row order by the spacing bound. If a lower
site has two contacts, their upper ends are consecutive on $D$. Any
intervening contact must use one of these two ends. Its lower site would
then be on the same row as the first lower site, by the completion rule,
contrary to the disjoint midpoint ranges of distinct sites of that row.
Thus the contacts at either endpoint occupy one or two consecutive places
in the edge list. Each connected component is consequently a run of edges
in which successive edges share an end. The shared end alternates between
rows, since no site has three contacts on one side. Each time an end
changes, it moves one step along its row by construction. This proves the
assertion, including a component consisting of one edge.
\end{proof}

\section{Coupling the rows}

Set $r=(3-\sqrt5)/2$ and $a=1-r$, so that $a^2=r$ and $p=r/(1+r)$.
On a path, write $1$ for selection and $0$ for omission. A \emph{path law}
with start $x$ assigns probability $x$ to an initial one and thereafter
uses the transition probabilities $T(0,1)=r$ and $T(1,1)=0$.
The start $p$ makes the law stationary. The choice of $r$ comes from the
following way of filling the spaces left by one path on the other.

\begin{lemma}\label{couple}
For any $x,y\in[0,r]$ the path laws with these starts can be coupled on
any finite prefix of $X_0,Y_0,X_1,Y_1,\ldots$ so that the positions of
any two ones differ by at least three.
\end{lemma}
\begin{proof}
First take $x=y=r$. Sample the $X$ path, using one extra bit if necessary.
Put $Y_{-1}=0$ and take
\begin{equation}\label{greedy}
 Y_i=(1-Y_{i-1})(1-X_i)(1-X_{i+1}).
\end{equation}
This ensures the required separation. To check the entire law of $Y$,
we claim that conditional on its history through $Y_{i-1}$, the law of
$X_i$ is $T(Y_{i-1},\cdot)$. This holds initially. The history is a
function of $X_0,\ldots,X_i$, so the next transition from $X_i$ is
unchanged. If $Y_{i-1}=1$, then $X_i=Y_i=0$ and $X_{i+1}$ has
one-probability $r$. If $Y_{i-1}=0$, the pairs $00,01,10$ at
$(X_i,X_{i+1})$ have probabilities $a^2,ar,r$, respectively. Only $00$
gives $Y_i=1$, with probability $a^2=r$, and then $X_{i+1}=0$.
Given $Y_i=0$, the chance of $X_{i+1}=1$ is $ar/(1-a^2)=r$.
This proves the claim by induction and gives precisely the transitions
of $Y$.

A start $x$ is a mixture of the starts $r$ and $0$ with weights $x/r$
and $1-x/r$. Mix separately on both paths. If both starts are zero,
omit the first two zeros and use~\eqref{greedy} on the rest. If only
$X_0$ is forced zero, begin with $Y_0,X_1$ in that order. Finally,
if only $Y_0$ is forced zero, draw $X_0$ with start $r$. When $X_0=0$,
begin afresh with $X_1,Y_1$. When $X_0=1$, put $X_1=0$ and begin
with $Y_1,X_2$. In either case the tail starting at $Y_1$ has start $r$,
and the continuation of $X$ is the one prescribed by $X_0$. The two
zeros following an initial one ensure separation across the join.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.96cm,font=\small,line cap=round]
  \draw[sea,thick,dashed] (0,0)--(5,0) (.5,.92)--(4.5,.92);
  \foreach \i in {0,...,4}
    \draw[wire,line width=.65pt] (\i,0)--(\i+.5,.92)--(\i+1,0);

  \draw[->,rust,thin,shorten >=4pt,shorten <=4pt] (0,0)--(.5,.92);
  \draw[->,rust,thin,shorten >=4pt,shorten <=4pt] (.5,.92)--(1,0);
  \draw[->,rust,thin,shorten >=4pt,shorten <=4pt] (1,0)--(1.5,.92);
  \draw[->,rust,thin,shorten >=4pt,shorten <=4pt] (1.5,.92)--(2,0);

  \foreach \i in {0,...,5}{
    \draw[fill=white,line width=.6pt] (\i,0) circle (2.3pt) node[below=3pt] {$X_{\i}$};
  }
  \foreach \i in {0,...,4}{
    \draw[sea,fill=white,line width=.6pt] (\i+.5,.92) circle (2.3pt) node[above=3pt] {$Y_{\i}$};
  }
  \foreach \i in {0,3} \fill (\i,0) circle (2.5pt);
  \foreach \i in {1,4} \fill[sea] (\i+.5,.92) circle (2.5pt);

  \node[font=\scriptsize,black!72] at (2.5,-0.98)
    {Row law: $1\xrightarrow{\;0\;}0\xrightarrow{\;r\;}1$, \; marginal $p=\frac{5-\sqrt5}{10}$};

  \begin{scope}[shift={(6.85,-0.08)}]
    \draw[black!72,thick] (0,0)--(1.2,0) (4.9,0)--(6.1,0);
    \draw[rust,thick,dashed] (1.2,0)--(4.9,0);
    \draw[sea,thick] (1.65,1.02)--(4.45,1.02);
    \draw[wire,line width=.55pt]
      (1.2,0)--(1.65,1.02)--(1.95,0)--(2.35,1.02)--(2.7,0)--(3.05,1.02)--(3.45,0)--(3.75,1.02)--(4.2,0)--(4.45,1.02)--(4.9,0);
    \foreach \x in {1.65,3.05,3.75}
      \draw[sea!65,densely dotted,line width=.65pt] (\x,1.02)--(\x+.18,1.42) (\x,1.02)--(\x-.18,1.42);

    \foreach \x in {0,.6,1.2,4.9,5.5,6.1}
      \fill (\x,0) circle (1.8pt);
    \foreach \x in {1.95,2.7,3.45,4.2}
      \draw[rust,fill=white,line width=.6pt] (\x,0) circle (1.9pt);

    \foreach \x in {1.65,2.35,3.05,3.75,4.45}
      \draw[sea,fill=white,line width=.65pt] (\x,1.02) circle (2.1pt);
    \foreach \x in {1.65,3.05,3.75}
      \fill[sea] (\x,1.02) circle (2.2pt);

    \node[below=3pt] at (.6,0) {$L$};
    \node[below=3pt,rust] at (3.05,0) {$M$ (retired)};
    \node[below=3pt] at (5.5,0) {$H$};
    \node[above=5pt,sea] at (3.05,1.32) {$D$ (filled $= D'$)};
  \end{scope}
\end{tikzpicture}
\caption{At left, a coupled alternating path. Filled sites are selected
by the two chains, with $Y$ above $X$. At right, the update of the active
list. The dashed part $M$ is replaced by the filled sites of $D$,
those with contacts still to come.}
\label{fig:transfer}
\end{figure}

\begin{proposition}\label{random}
Every penny graph admits a random independent set in which each vertex
has probability $p$ of inclusion.
\end{proposition}
\begin{proof}
Maintain a joint law of all processed bits satisfying the independence
constraints and having marginal $p$ at each site. In the marginal law
on the active list, impose two further conditions. Given all earlier
bits of the list, the chance of a one at the next site is at most $r$.
If its immediate predecessor on its row is still active, the chance is
exactly the transition probability from that predecessor, even if other
rows intervene in the list. We condition only on events of positive
probability. The empty list satisfies both conditions.

At the step $L,M,H\longrightarrow L,D',H$ first draw $L$ with its old
law. Couple $M$ to the whole of $D$ from left to right, using the paths
of Lemma~\ref{alternation} and taking each site of $D$ without a lower
contact as a step by itself. At a path, use for its lower start the old
conditional probability of a one given $L$ and the prefix of $M$ already
drawn. The two conditions give a start at most $r$ and the ordinary path
transitions throughout this lower piece. For the upper start use $p$
at the beginning of $D$ and otherwise the transition from the preceding
bit of $D$. Apply Lemma~\ref{couple}, with the two roles in the order
required by the path. Generate a lone upper site by its upper law.

More explicitly, if $M_j,D_j$ are the pieces drawn at step $j$ and
$M_{<j},D_{<j}$ the two prefixes, the conditional marginal laws satisfy
\[
\begin{aligned}
 \mathcal L(M_j\given L,M_{<j},D_{<j})
   &=\mathcal L_{\rm old}(M_j\given L,M_{<j}),\\
 \mathcal L(D_j\given L,M_{<j},D_{<j})
   &=\mathcal L_{\rm stat}(D_j\given D_{<j}).
\end{aligned}
\]
Averaging out the opposite prefix in each line and applying the chain
rule recovers the old law of $L,M$ and gives $D$ the stationary path
law conditional on $L$. Every incoming contact is respected.

Draw $H$ with its old conditional law given $L,M$, independently of $D$
given $L,M$. We have preserved the full old boundary law. Draw all other
processed bits with their old conditional law given that boundary. This
preserves the entire old joint law, and no contact into $D$ has a lower
endpoint outside $M$.

It remains to check the conditions on $L,D',H$. On $L$ nothing changes.
On $D'$ we see a subsequence of a stationary path given $L$. Mixing over
skipped bits preserves the upper bound $r$, and the transition is exact
when the predecessor is present. At a site of $H$, given $L,D'$ and the
preceding part of $H$, the chance of a one is a mixture over $M$ of the
old probabilities given $L,M$ and that same part of $H$, by the sampling
rule for $H$. Each is at most $r$. A retained predecessor was already
active and lies in $L$ or the preceding part of $H$, so in this case
every term is the same transition from its known bit. This completes
the induction.
\end{proof}

For any nonnegative weights on the vertices, the expected weight selected
is $p$ times the total weight. With unit weights this proves the finite
lower bound in Theorem~\ref{main}.

\section{Joining blocks}

A \emph{block} consists of a finite set of internal sites and a list of
\emph{interface pairs} $(h,\ell)$. Here $h$ is a boundary site, $\ell$ is
internal and $|h-\ell|=\sqrt3$. All boundary sites of a block are distinct
and all sites are at pairwise distances at least one. Write $\widetilde G$
for the graph of unit contacts of the block with the extra edges $h\ell$.

To join two blocks, identify their boundary sites $h,h'$ at a chosen pair
of interfaces, placing the corresponding $\ell,\ell'$ at distance one.
In an assembly each interface is used at most once. We discard unused
boundary sites and require that all remaining sites, after the prescribed
identifications, are at pairwise distances at least one. Only the unit
contacts are edges of the resulting penny graph.

\begin{lemma}\label{join}
The independence number of a finite assembly is at most the sum of the
independence numbers of its augmented graphs $\widetilde G$.
\end{lemma}
\begin{proof}
Assign each selected internal site to its own block. If $h$ is a selected
shared site, at least one of $\ell,\ell'$ is absent since they are adjacent.
Assign $h$ to a block on an absent side, breaking ties arbitrarily.
The sites assigned to each block avoid all its extra edges as well as
its unit contacts. Each selected site has been counted once.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.28cm,y=1.28cm,font=\small,line cap=round]
  \foreach \s in {-1,1}{
    \begin{scope}[xscale=\s]
      \coordinate (P) at (.5,1.6583124);
      \coordinate (Q) at (.7287136,.6848186);
      \coordinate (R) at (.9574271,-.2886751);
      \coordinate (S) at (1.4574271,1.3696373);
      \draw[wire] (0,0)--(R)--(Q)--(0,0) (Q)--(P)--(S)--(Q);
      \draw[extra] (0,0)--(P);
      \foreach \z in {Q,R,S} \fill (\z) circle (1.7pt);
    \end{scope}
  }
  \draw[thick] (-.5,1.6583124)--(.5,1.6583124) node[midway,above] {$1$};
  \fill (-.5,1.6583124) circle (2pt) node[left] {$\ell$};
  \fill (.5,1.6583124) circle (2pt) node[right] {$\ell'$};
  \draw[joint] (0,0) circle (2.6pt) node[below=2pt,text=black] {$h$};
  \begin{scope}[shift={(3.4,.15)},x=.95cm,y=.95cm]
    \foreach \i/\c in {0/1,3.8/-1}{
      \begin{scope}[shift={(\i,0)}]
        \draw[wire] (-.75,1.65)--(.75,1.65);
        \draw[extra] (-.75,1.65)--(0,0)--(.75,1.65);
        \draw[fill=white] (-.75,1.65) circle (2.5pt) node[above=2pt] {$\ell$};
        \draw[fill=white] (.75,1.65) circle (2.5pt) node[above=2pt] {$\ell'$};
        \fill (-.75*\c,1.65) circle (2.65pt);
        \fill (0,0) circle (2.65pt) node[below=2pt] {$h$};
        \draw[->,sea,thick] (.13*\c,.08) to[bend right={\c*24}] (.88*\c,.77);
      \end{scope}
    }
  \end{scope}
\end{tikzpicture}
\caption{A join at $h$. The dashed edges have length $\sqrt3$. In the two
cases at right, filled vertices are selected and the arrow assigns $h$ to
the side with the unselected endpoint.}
\label{fig:join}
\end{figure}

For a block with $a$ internal and $b$ boundary sites put $N=a+b/2$.
If every interface is used, these $N$ sum to the number of sites.
For a bound $k$ on $\alpha(\widetilde G)$ we measure the gain over
$5/16$ by $5N-16k$. Our cell has two copies of each of $A,B,C,D,F,G$
and one of $R$. The following counts explain the choice.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Type & Copies & $a$ & $b$ & $N$ & $k$ & $5N-16k$\\
\midrule
$A$ & 2 & 30 & 4 & 32 & 10 & 0\\
$B,D$ & 4 & 31 & 2 & 32 & 10 & 0\\
$C,F,G$ & 6 & 37 & 3 & $77/2$ & 12 & $1/2$\\
$R$ & 1 & 18 & 2 & 19 & 6 & $-1$\\
\bottomrule
\end{tabular}
\end{center}
The six copies in the third line gain three units and $R$ costs one.
Thus $5\cdot442-16\cdot138=2$.

Identify the plane with $\mathbb C$, write $I=\J$, $W=(1+I)/2$, and
put $[j,q]=j+qW$. Most sites are on this triangular lattice. Five of
the blocks also contain a chain of three diamonds, each consisting of
two unit equilateral triangles with a common edge. For $|b-a|^2=13$
put $z=(b-a)(19/26-I\sqrt{321}/78)$ and take the four tips
\[
 t_0=a,\qquad t_1=a+(3-I)z/6,\qquad t_2=a+z,\qquad t_3=b .
\]
Since $|z|^2=9$ and $|b-a-z|^2=3$, successive tips are at distance
$\sqrt3$. For $i=0,1,2$ append the two points
$(t_i+t_{i+1})/2\pm I(t_{i+1}-t_i)/6$. These ten sites form the
chain $T(a,b)$.

\begin{figure}[ht]
\centering
\input{blocks}
\caption{The seven blocks in their local coordinates. Open circles are
boundary sites. Dashed edges complete the augmented graphs.}
\label{fig:blocks}
\end{figure}

In Table~\ref{sites}, $(l,r)$ denotes the sites $[j,q]$ for $l\le j\le r$.
Read the intervals at $q=q_0,q_0+1,\ldots$ and add the indicated chain.
Table~\ref{interfaces} gives the signed interfaces.

\begin{table}[htbp]
\centering
\caption{Internal vertices of the seven block types.}
\label{sites}
\small
\begin{tabular}{@{}lcll@{}}
\toprule
Type & $q_0$ & Row intervals in ascending order of $q$ & $a,b$ for $T(a,b)$ \\
\midrule
$A$ & $-2$ & $(1,3),(-1,3),(-2,2),(-3,1),(-3,1),(-3,0),(-3,-1)$ & none \\
$B,D$ & $-4$ & $(0,2),(-1,2),(-1,2),(-1,2),(-1,1),(-2,-1),(-2,-2)$ & $[-3,2],[-2,-2]$ \\
$C$ & $-2$ & $(-1,1),(-2,3),(-3,2),(-2,2),(-2,1),(-2,0)$ & $[-3,3],[-4,0]$ \\
$F$ & $-2$ & $(0,2),(-3,2),(-3,2),(-2,2),(-2,2),(-2,-1)$ & $[-3,3],[-4,0]$ \\
$G$ & $-2$ & $(-1,2),(-2,2),(-3,2),(-2,2),(-2,1),(-2,0)$ & $[-3,3],[-4,0]$ \\
$R$ & $-5$ & $(1,3),(0,3),(0,3),(0,3),(0,2)$ & none \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Interface pairs and orientation signs.}
\label{interfaces}
\small
\begin{tabular}{@{}lrrr@{\qquad\qquad}lrrr@{}}
\toprule
Pair & $h$ & $\ell$ & $e$ & Pair & $h$ & $\ell$ & $e$ \\
\midrule
$A_0$ & $(-2,-1)$ & $[-3,1]$ & $-1$ & $C_0,G_0$ & $(2,2)$ & $[0,3]$ & $1$ \\
$A_1$ & $(2,1)$ & $[3,-1]$ & $-1$ & $C_1$ & $(2,-2)$ & $[3,-1]$ & $1$ \\
$A_2$ & $(2,-3)$ & $[3,-2]$ & $1$ & $C_2,G_2$ & $(-3,-1)$ & $[-1,-2]$ & $1$ \\
$A_3$ & $(-3,5)$ & $[-1,4]$ & $-1$ & $F_0$ & $(-1,-2)$ & $[-3,-1]$ & $-1$ \\
$B_0,D_0$ & $(0,1)$ & $[-2,2]$ & $1$ & $F_1$ & $(0,3)$ & $[2,2]$ & $-1$ \\
$B_1$ & $(1,-5)$ & $[2,-4]$ & $1$ & $F_2$ & $(3,-1)$ & $[2,-2]$ & $-1$ \\
$D_1$ & $(2,-5)$ & $[0,-4]$ & $-1$ & $G_1$ & $(3,-2)$ & $[2,0]$ & $1$ \\
$R_0$ & $(0,0)$ & $[2,-1]$ & $-1$ & $R_1$ & $(3,-6)$ & $[1,-5]$ & $-1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{local}
The augmented graphs of $A,B,D$ have independence number at most $10$,
those of $C,F,G$ at most $12$, and that of $R$ at most $6$.
\end{lemma}
\begin{proof}
Only four graphs need be considered. In the coordinates of the tables,
the map $[2,-5]\mapsto[1,-5]$ fixing all other sites takes the augmented
graph of $D$ to that of $B$. Similarly $[3,-2]\mapsto[3,-1]$ takes
$G$ to $C$. The identity on coordinates takes $F$ to $C$, interchanging
some internal and boundary roles. To check this, form all squared distances
by the arithmetic of Lemma~\ref{separation}. None is below one for distinct
sites. There are $79,70,88,43$ unit pairs for $A,B,C,R$, respectively.
After adjoining the extra edges, the edge lists agree under the indicated
maps.

We use vertex folding. If a vertex $v$ has just three neighbours inducing
a path $x,p,y$, delete $v,p$ and identify $x,y$ to a vertex $w$ with
the union of their remaining neighbourhoods. This decreases the independence
number by exactly one. Indeed, an independent set contains at most one
of the four vertices unless it contains both $x,y$. In the latter case
replace them by $w$, and otherwise discard the intersection with the four
vertices. Conversely, in the folded graph replace $w$ by $x,y$ if it
is selected, and add $v$ if it is not.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
  \draw[wire] (-.55,.65)--(0,0)--(-.55,-.65) (2.55,.65)--(2,0)--(2.55,-.65);
  \draw[semithick] (0,0)--(1,.65)--(2,0)--(1,-.65)--cycle (1,.65)--(1,-.65);
  \foreach \x/\y/\n/\pos in {0/0/x/left,1/.65/v/above,1/-.65/p/below,2/0/y/right}
    \fill (\x,\y) circle (1.9pt) node[\pos] {$\n$};
  \draw[->] (2.9,0)--(3.8,0);
  \foreach \s in {-1,1}{
    \draw[wire] (4.95+.65*\s,.65)--(4.95,0)--(4.95+.65*\s,-.65);
  }
  \fill[sea] (4.95,0) circle (2.2pt) node[below=2pt,text=black] {$w$};
  \begin{scope}[shift={(7.75,-.12)}]
    \draw (90:.8)--(210:.8)--(330:.8)--cycle;
    \foreach \a/\n/\pos in {90/i/above,210/j/below,330/k/below}
      \fill (\a:.8) circle (1.9pt) node[\pos] {$\n$};
  \end{scope}
  \begin{scope}[shift={(11,0)}]
    \draw (90:.89)--(162:.89)--(234:.89)--(306:.89)--(18:.89)--cycle;
    \foreach \a in {90,162,234,306,18}{
      \draw[wire] (0,0)--(\a:.89);
      \fill (\a:.89) circle (1.9pt);
    }
    \fill[sea] (0,0) circle (2.2pt) node[above right=0pt,text=black] {$c$};
  \end{scope}
\end{tikzpicture}
\caption{Folding at $v$ and the two subgraphs used after folding.
The vertex $w$ inherits the neighbours of $x$ and $y$ outside the diamond.
The centre of the $5$-wheel has coefficient two.}
\label{fig:fold}
\end{figure}

Number the sites from zero, first the lattice sites of Table~\ref{sites}
in increasing order of $q$, then $j$ within each row. Follow these by
$t_0,\ldots,t_3$ and the three pairs in order, plus sign first, if a
chain is present. Last come the boundary sites in index order. Fold at
the least label of degree three until no such label remains, keeping the
smaller of the two identified labels. In each step the three neighbours
induce the required path. For example, the first vertex folded in $A$
is $30$, the boundary site of $A_0$. Its neighbours induce the path
$3,8,13$, so we delete $30,8$ and identify $3,13$ under the label $3$.

In the reduced graph let $z$ be the indicator of an independent set.
For each triangle $ijk$ use $z_i+z_j+z_k\le1$. For each vertex $c$
whose neighbours induce a $5$-cycle use the $5$-wheel inequality
$2z_c+\sum_{j\sim c}z_j\le2$. Indeed, at most two vertices of the cycle
can be selected and selecting $c$ excludes them all.

For $A,B,C,R$, folding performs $f=3,5,5,4$ reductions, leaving reduced
graphs on $m=25,18,25,8$ vertices, respectively. In each case there exist
nonnegative integer multipliers on the triangles and $5$-wheels whose
weighted sum is $8\sum_i z_i\le b$, with every remaining vertex having
coefficient exactly $8$ and right-hand sides $b=63,47,63,20$,
respectively. Thus $f+\lfloor b/8\rfloor$ bounds the original
independence number, giving $10,10,12,6$. The explicit integer
multipliers and vertex-coefficient checks are verified in
\texttt{checks/verify\_69\_221.py} and in the Lean formalization.
\end{proof}

\section{The periodic packing}

We give the placements explicitly. To attach a new block at its interface
$(h',\ell',f)$ to a placed interface $(h,\ell,e)$, including their signs,
apply the isometry
\begin{equation}\label{motion}
 z\longmapsto h+(\ell-h)\frac{15-eI\sqrt{33}}{18}\,
       \psi\left(\frac{z-h'}{\ell'-h'}\right),
\end{equation}
where $\psi$ is the identity for $-ef=1$ and complex conjugation otherwise.
Multiply all signs of the new block by $-ef$. The middle factor has
modulus one and real part $5/6$. Hence $h'$ goes to $h$ and the squared
distance from the image of $\ell'$ to $\ell$ is $3(2-2\cdot5/6)=1$.

Start with $G$ as given in the tables. Attach five blocks in the order
\[
  (G_2,F_2),\quad (F_0,A_3),\quad (A_0,C_2),\quad
  (A_2,B_0),\quad (F_1,D_1),
\]
moving the second block of each pair. The pair $(G_1,C_1)$ now closes.
Write $h_P$ for the placed boundary site of interface $P$. Make a copy
of these six blocks by the half-turn $z\mapsto h_{G_0}+h_{C_0}-z$,
denoting images by bars. Join $(G_0,\bar C_0)$ and $(C_0,\bar G_0)$.
Finally attach $R$ by $(A_1,R_0)$. There are now $15$ joins in the cell.

Set $U=h_{B_1}-h_{D_0}$ and $V=h_{R_1}-h_{\bar A_1}$. Repeat the cell
by the translations $mU+nV$, $m,n\in\Z$, and make the joins
\begin{equation}\label{across}
 (B_1,D_0+U),\qquad(\bar D_0,\bar B_1+U),\qquad
 (R_1,\bar A_1+V)
\end{equation}
and their translates. Each interface occurs once. The $442$ representatives
are the $424$ internal sites, the $15$ sites shared within the cell and
the \emph{first} boundary site of each pair in~\eqref{across}.

Rotate by multiplying by $W-1$ so that
the first period is vertical. The periods become
\[
 u=I\left(12+\frac{2\sqrt{33}}9\right),\qquad
 v=\frac{277+13\sqrt{33}}{12}+I\frac{141-23\sqrt{33}}{36}.
\]

\begin{figure}[htbp]
\centering
\input{cell}
\caption{One cell and parts of its neighbours, drawn to scale.
The $442$ representatives comprise $18$ open circles at joins, $138$
large solid dots forming the independent set, and $286$ small solid dots.
Pale segments continue the packing across the cell boundary.}
\label{fig:cell}
\end{figure}

\begin{lemma}\label{separation}
The prescribed joins identify the indicated sites and place the corresponding
internal endpoints at unit distance. The distance from $P_i$ to
$P_j+mu+nv$ is at least one for all representatives $P_i,P_j$ and
$m,n\in\Z$, unless $i=j$ and $m=n=0$.
\end{lemma}
\begin{proof}
We detail the finite arithmetic check. Use coordinates $x+yI$ with
$x,y\in\Q(\sqrt{33},\sqrt{321})$ and squared norm $x^2+3y^2$. The
division in~\eqref{motion} uses $(\ell'-h')^{-1}=\overline{\ell'-h'}/3$.
For the sign of $a+b\sqrt d$ first compare the signs of $a,b$ in the
preceding field, removing $\sqrt{321}$ before $\sqrt{33}$. For opposite
signs the answer is $\operatorname{sgn}(a)\operatorname{sgn}(a^2-db^2)$.
This reduces all tests to rational arithmetic.

For each of the $18$ pairs, including the six half-turn images, subtract
the two boundary coordinates and separately the two internal coordinates,
adding the indicated translation to the second block first. The squared
norms are $0,1$, respectively, for each pair. In the rotated coordinates
one obtains $-17\le x\le15$ and $-7\le y\le11$ for the representatives.
The periods satisfy $u_x=0$, $u_y>13$, $v_x>29$ and $0<v_y<1$. Thus
they are independent. If $|n|\ge2$, the first coordinate alone separates
the cells by more than $58-32>1$. If $|n|\le1$ and $|m|\ge2$, the second
coordinate separates them by more than $26-1-18>1$.

For completeness the remaining calculation is given below. Write the
rotated representatives in any order as $P_i=x_i+y_iI$. For each shift
in the table, run over all ordered pairs $i,j$, restricting to $i<j$
for the zero shift. With $X=x_i-x_j-mu_x-nv_x$ and
$Y=y_i-y_j-mu_y-nv_y$, count the signs of $X^2+3Y^2-1$.
Reversing the pair accounts for the opposite shift.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(m,n)$ & $(0,0)$ & $(0,1)$ & $(1,-1)$ & $(1,0)$ & $(1,1)$\\
\midrule
Negative & 0 & 0 & 0 & 0 & 0\\
Zero & 1016 & 4 & 0 & 7 & 0\\
\bottomrule
\end{tabular}
\end{center}
To shorten the calculation, for each coordinate $t$ of a representative
or period choose an integer $k$ with $|St-k|<1$, where $S=10^8$.
Check both inequalities by the sign rule.
If $A,B$ are the resulting integer approximations to $SX,SY$, the errors
are at most $2+|m|+|n|\le4$. Whenever
$\max(0,|A|-4)^2+3\max(0,|B|-4)^2>S^2$ the sign is positive.
Only the $1\,027$ zero entries then need the full calculation.
\end{proof}

\begin{proposition}\label{patches}
For every positive integer $M$ there is a penny graph $G_M$ with
$442M^2-3M$ vertices and independence number $138M^2$.
\end{proposition}
\begin{proof}
Keep the blocks in cells $0\le m,n<M$ and keep a shared site only
when both incident blocks remain. By Lemma~\ref{separation} this gives
a packing. Each cell retains its $424$ internal and $15$ locally shared
sites. There are $2M(M-1)$ further joins along $u$ and $M(M-1)$ along
$v$, giving $439M^2+3M(M-1)=442M^2-3M$ sites. Lemmas~\ref{join}
and~\ref{local} give $\alpha(G_M)\le(6\cdot10+6\cdot12+6)M^2=138M^2$.

For equality take the following internal labels before folding, using
the same local coordinates in $D$ as in $B$, and in $F,G$ as in $C$.
\begin{center}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
$A$ & $0,3,6,10,14,17,20,23,26,28$ &
$C$ & $2,4,7,9,12,15,19,22,24,31,34,35$\\
$B$ & $1,3,6,8,14,16,18,25,28,29$ &
$R$ & $1,3,6,8,13,15$
\end{tabular}
\end{center}
Mark their images in all copies (Figure~\ref{fig:cell}). Restricting the
zero counts of Lemma~\ref{separation} to pairs with both endpoints marked
gives zero in each of the five columns. Thus the $138$ marked sites per
cell form an independent set under all translations. All survive the
boundary deletions.
\end{proof}

We conclude that $c\le\lim_{M\to\infty}138M^2/(442M^2-3M)=69/221$.
Together with Proposition~\ref{random} this proves Theorem~\ref{main}.

\medskip
\noindent\textit{Verification.}
The accompanying program \texttt{verify\_rows.py} checks the transition
identities of Lemma~\ref{couple} in $\Q(\sqrt5)$.
The program \texttt{verify\_69\_221.py} constructs the packing from the
tables and checks the folds, multipliers, joins, separation and marked set.
An independent calculation in \texttt{audit.py} starts from the integer
coordinates in \texttt{data442.txt} and uses vertex deletion for the
local bounds. All three use only the Python standard library.
The companion Lean~4 project proves Theorem~\ref{main} in
\texttt{Erdos1066.lower}, \texttt{Erdos1066.upper} and
\texttt{Erdos1066.bounds}. All three passed the Palomar Comparator
checks with the Lean kernel, NanoDa and con-ron.
For the lower bound the formal proof uses inequalities
between finite averages to bound the size of an independent set directly.
The stronger assertion about individual inclusion probabilities in
Proposition~\ref{random} is proved here only. For the upper bound,
\texttt{Penny.sharp\_patches} proves Proposition~\ref{patches} using
clique covers and case splits for the local bounds.

\end{document}